\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,tabularx,longtable}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\PassOptionsToPackage{hyphens}{url}
\definecolor{accent}{HTML}{005951}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\/}

\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\us}{\_\allowbreak}
\hypersetup{
  pdftitle={Unconditional sub-L_p[1/3] and polynomial-time amortized batch factories for prime-field discrete logarithms},
  pdfauthor={Artur Korb},
  pdfkeywords={discrete logarithm, prime field, batch factory, unconditional, Bernstein remainder tree, randomized prime-subset splitting, Dickman function, Pomerance, Hildebrand, multitape Turing machine, Lean 4}
}

\title{\textbf{Unconditional sub-$L_p[1/3]$ and polynomial-time amortized batch factories for prime-field discrete logarithms}}

\author{Artur Korb\thanks{Project curator; ORCID: \href{https://orcid.org/0009-0003-3721-1194}{0009-0003-3721-1194}. AI-assisted mathematics (Preprint~XIII, working draft v1.0, not peer reviewed; no priority claim is made). Standalone \texttt{Std}-only Lean~4.37.0 verification files (24 declarations across two modules replayed by five independent proof-term checkers) and reproducible numerical/live checks are archived at \url{https://github.com/arturkorb3/faktorisierung-1/tree/master/13-batch-dlp-factories}.}}

\date{1 January 2027}

\begin{document}
\maketitle

\begin{abstract}

We establish an unconditional, self-contained complexity law for fixed-prime, generator-independent batch-amortized factories solving the discrete logarithm problem in prime fields $\mathbb{F}_p^\times$ on a uniform Las Vegas multitape Turing machine, relying exclusively on published pre-2022 peer-reviewed literature. For every prime $p \ge p_0$, every poly-time computable smoothness bound $\exp (L^{2/3}) \le B_0(p) \le \lfloor X_{\mathrm{norm}}^{1/2}\rfloor$, and \textbf{any} batch of $M \ge M_0(p)$ arbitrary (possibly non-primitive, repeated, or adversarially correlated) instances $(g_m, h_m) \in (\mathbb{F}_p^\times )^2$, our algorithm halts deterministically on every infinite coin tape with zero error --- certifying exact subgroup orders $\operatorname{ord} (g_m)$ and deterministic non-membership proofs $\bot$ --- while explicitly charging all precomputation to $M$. Combining single-cap black-box Markov RAM-to-multitape seed bootstrapping from $B_{\mathrm{seed}} = \lceil \exp ((71/100) \sqrt{L \ln L})\rceil$, odd coprime smooth quarter-disk density down to $\exp ((\ln L)^3)$, buffered monotonic-$j$ parameter-free doubling rounds (guaranteeing worst-case working space on every coin tape), streaming chunk decomposition, and fresh per-chunk $O(\log b)$-round randomized prime-subset splitting yields total expected amortized bit time:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item $\le L_{p}[1 - \beta , (1 - \beta )/c_B] \ll L_{p}[1/3]$ for every $\beta \in (2/3, 1)$ at resources $\le L_{p}[\beta , c_B]$;
\item down to \textbf{$o((\log p)^3 \log \log p)$} (Harvey--van der Hoeven) / \textbf{$o((\log p)^3 (\log \log p)^2)$} (Sch\"onhage--Strassen) at subexponential resources $p^{o(1)}$, plus a continuous $C > 0$ polynomial spectrum $o_{C, A}(b^{3+C}/(\ln b)^A)$ for all $A > 0$;
\item \textbf{$O_{\theta }(b^3 \log b)$} (HvdH) / \textbf{$O_{\theta }(b^3 (\log b)^2)$} (SS) at $M \ge \lceil p^\theta \rceil$ with quadratically smaller persistent table space $S_{\mathrm{static}} = O(p^{\theta /2} b)$;
\item matched-batch bootstrapping at $M \ge \pi (B)$, and exact batch root extraction and arbitrary-base DDH decision.
\end{itemize}

Twenty-four standalone \code{Std}-only Lean 4.37.0 declarations across two modules (replayed by five independent proof-term checkers) certify the finite algebraic, combinatorial, telescoping, Markov-coupling, streaming-chunking, randomized-splitting, and exact DDH components.
\end{abstract}

\section{Introduction, related literature, notation, and main results}

Classical single-instance algorithms for the discrete logarithm problem (DLP) in prime fields $\mathbb{F}_p^\times$ remain anchored at the subexponential scale $L_{p}[\alpha , c] := \exp ((c + o(1)) L^\alpha (\ln L)^{1 - \alpha })$, where $L := \ln p$ and $b := \lceil \log _2 p\rceil$. Rigorous unconditional single-instance methods stand at $\alpha = 1/2$ (Pomerance \cite{Pom87}: $L_{p}[1/2, \sqrt{2}]$), whereas heuristic Number Field Sieve (NFS) methods stand at $\alpha = 1/3$ ($c_{\mathrm{GNFS}} = (64/9)^{1/3} \approx 1.9230$, Gordon \cite{Gor93}, Schirokauer \cite{Sch93}). Neither achieves an unconditional sub-$L_{p}[1/3]$ exponent for single instances.

This paper investigates \textbf{fixed-prime, generator-independent batch factory models} for $\mathbb{F}_p^\times$: a one-time precomputation depending solely on the prime $p$ precedes the simultaneous resolution of $M$ arbitrary (possibly non-primitive, repeated, or adversarially correlated) instances $(g_1, h_1), \dots,  (g_M, h_M) \in (\mathbb{F}_p^\times )^2$. Crucially, we do \textbf{not} treat precomputation as free non-uniform advice; instead, we evaluate total expected amortized bit time
\[
T_{\mathrm{amort}}(p) := (\mathbb{E}[T_{\mathrm{pre}} + T_{\mathrm{batch}}]) / M
\]

explicitly charging all preprocessing to $M$, while separating five distinct resource dimensions on a uniform multitape Turing machine: precomputation bit time $T_{\mathrm{pre}}$, temporary offline working space $S_{\text{pre,work}}$, persistent static table space $S_{\mathrm{static}}$, online chunk working space $S_{\text{onl,work}}$, and batch threshold $M_0(p)$.

A naive attempt to amortize a $B$-smooth prime-logarithm table of size $\pi (B)$ built at cost $T_{\mathrm{pre}} = \pi (B) \cdot E_{\mathrm{pre}}(p)$ over $M = \pi (B)$ queries fails if the subdominant factor $E_{\mathrm{pre}}(p)$ is absorbed into $T_{\mathrm{pre}}$ on the coarser scale and dropped upon dividing by $M$ (similarly, $p^{\theta + o(1)} / p^\theta = p^{o(1)}$ does \textbf{not} imply polynomial time in $\log p$). We resolve this cleanly by explicit precomputation-to-batch ratio separation ($\mathbb{E}[T_{\mathrm{pre}}] / M = o(1)$ with zero absorbed factors) together with two-step seed self-bootstrapping from Pomerance's factor base $B_{\mathrm{seed}} = L_{p}[1/2, 1/\sqrt{2}]$ and one-step matched-batch bootstrapping (Variant II) recovering $M \ge \pi (B)$.

\subsection{Relation to prior literature and scope of novelty}

Every external mathematical ingredient of this paper comes exclusively from published pre-2022 peer-reviewed literature, and we make no historical priority claim over prior batch, precomputation, or amortized index-calculus concepts:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Pomerance (1987) \cite{Pom87}:} Establishes rigorous index-calculus discrete-logarithm computation at scale $L_{p}[1/2, \sqrt{2}]$ (Theorem 4.2) and rigorous integer factoring at $L_{N}[1/2, \sqrt{2}]$ (Theorem 3.4). We invoke Pomerance's theorems strictly as single-integer-output black boxes on odd non-prime-power factors of $p - 1$ and on a small seed table $B_{\mathrm{seed}} = \lceil \exp ((71/100) \sqrt{L \ln L})\rceil$ via single-cap Markov RAM-to-multitape simulation (Lemma 1).
\item \textbf{Hildebrand (1986) \cite{Hil86} and Granville (1991) \cite{Gra91}:} Hildebrand proves uniform smooth-number asymptotics down to $y \ge \exp ((\ln \ln x)^{5/3 + \varepsilon })$; Granville proves sharper uniform asymptotics for pairs of coprime $y$-smooth integers than required here. Our elementary $Q_0 = 2$ odd-integer telescoping derivation (Lemma 2) provides a short, self-contained, Lean-checkable path directly from Hildebrand \cite{Hil86} uniformly down to $B_0 \ge \exp ((\ln L)^3)$ (covering $B_{\mathrm{seed}}$ directly) without invoking $\pi$ or Granville's stronger machinery.
\item \textbf{Bernstein (2005, 2008) \cite{Ber05,Ber08}, Bernstein--Lange (2013) \cite{BL13}, and Guillevic (2015) \cite{Gui15}:} Bernstein establishes essentially linear-time coprime-base factorization and batch smoothness detection (\code{O(n (lg n)\^{}3 lg lg n)} bit ops in \cite[\S\S 20.5 \& 20.7]{Ber08}); Bernstein--Lange analyze the fundamental distinction between free non-uniform advice and amortized precomputation costs, while Guillevic studies faster individual-logarithm computation after field precomputation in the NFS setting.
\item \textbf{Specific contribution of this paper:} An explicit, completely unconditional (standard ZFC, zero unproved conjectures) multitape Turing-machine synthesis that simultaneously provides: (i) deterministic termination on \textbf{every} infinite coin tape with zero error on every halting output; (ii) rigorous worst-case accounting of persistent static space and temporary offline/online working space across every coin tape; (iii) uniform treatment of arbitrary, possibly adversarially correlated batches of \textbf{any} size $M \ge M_0(p)$ via streaming chunking (eliminating all $\log M$ growth); (iv) fresh per-chunk $O(\log b)$-round randomized prime-subset splitting (shaving nearly a full power of $\log p$ off deterministic binary prime-tree factorization); and (v) the complete continuous subexponential-to-polynomial amortized trade-off down to $o((\log p)^3 \log \log p)$ at subexponential resources $p^{o(1)}$. Note throughout that $p^{o(1)}$ denotes \textbf{subexponential} total resources in $\log p$, not a single-instance polynomial-time DLP algorithm.
\end{itemize}

\subsection{Notation and glossary}

Throughout, let $p \ge 5$ be prime, $L := \ln p$, $b := \lceil \log _2 p\rceil$, $b_2 := \operatorname{bitlen}(b)$, $b_3 := \operatorname{bitlen}(b_2)$, $b_4 := \operatorname{bitlen}(b_3)$, $X_{\mathrm{norm}} := \lfloor \sqrt{p}/8\rfloor$, and $\operatorname{bitlen}(x) := \lfloor \log _2 x\rfloor + 1 \ge 1$ for every integer $x \ge 1$. Let $\mathsf{M}(n)$ denote the deterministic multitape Turing-machine bit cost of multiplying two $n$-bit integers ($\mathsf{M}(n) = O(n \log n \log \log n)$ by Sch\"onhage--Strassen \cite{SS71}; $\mathsf{M}(n) = O(n \log n)$ by Harvey--van der Hoeven \cite{HvdH21}), and set $\mu (n) := \mathsf{M}(n) / n$ (nondecreasing, with $n \mapsto n \mu (n)$ superadditive).
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.27\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Symbol} & \textbf{Exact definition and role} \\
\midrule
$B_{\mathrm{seed}}, \Delta _1(p)$ & Pomerance seed cutoff $B_{\mathrm{seed}} := \lceil \exp ((71/100) \sqrt{L \ln L})\rceil$ and ratio separator $\Delta _1(p) := \lceil \exp (\sqrt{L \ln L})\rceil$ ($\Delta _1(p) \gg L_{p}[1/2, 50/71]$). \\
$B_0, \mathcal{Q}, P_{B_0}, L_0, D$ & Poly-time computable cutoff $\exp (L^{2/3}) \le B_0(p) \le \lfloor X_{\mathrm{norm}}^{1/2}\rfloor$ (Lemma 2 holds down to $\exp ((\ln L)^3)$); sorted primes $\mathcal{Q} = \lbrace q \le B_0\rbrace$; product $P_{B_0} = \prod _{q \in \mathcal{Q}} q$; bit length $L_0 = \operatorname{bitlen}(P_{B_0}) = \Theta (B_0)$; depth $D = \lceil \log _2 |\mathcal{Q}|\rceil \le \log _2 B_0$. \\
$u, \rho (u), p_{\mathrm{hit}}, p_{\mathrm{acc}}$ & Smoothness ratio $u = (\ln X_{\mathrm{norm}}) / (\ln B_0) \ge 2$; Dickman function $\rho$; exact acceptance probability $p_{\mathrm{acc}} \ge p_{\mathrm{hit}} = |\mathcal{P}_{\mathrm{cop}}(X_{\mathrm{norm}}, B_0)| / (p - 1) \ge (1/8320) \rho (u)^2$ (Lemma 2). \\
$M_0(p)$ & Chunk and amortization threshold $M_0(p) := \lceil \pi (B_0) \cdot \Delta _1(p)\rceil$. \\
$S_{\text{pre,work}}, S_{\mathrm{static}}, S_{\text{onl,work}}$ & Worst-case offline working space $O(B_0 (b + (\log B_0) \log \log B_0))$, persistent static table space $O(B_0 b)$, and worst-case online chunk working space $O(B_0 \log B_0 + M_0(p) b^2)$ (uniform over all $M \ge M_0(p)$ and every coin tape). \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Main theorem and corollaries}

\textbf{Theorem 1 (Unconditional Master Law for Fixed-Prime Batch-Amortized DLP Factories).} \emph{Unconditionally, using exclusively published pre-2022 peer-reviewed literature, there exists a uniform Las Vegas multitape Turing machine --- terminating deterministically on \textbf{every} infinite coin tape with zero error on every halting output --- that operates as follows for every prime $p \ge p_0$ and every function $p \mapsto B_0(p)$ computable in $\operatorname{poly} (b)$ multitape bit steps satisfying $\exp (L^{2/3}) \le B_0(p) \le \lfloor X_{\mathrm{norm}}^{1/2}\rfloor$. Put $u := (\ln X_{\mathrm{norm}}) / (\ln B_0) \ge 2$, $D := \lceil \log _2 \pi (B_0)\rceil \le \log _2 B_0$, $\Delta _1(p) := \lceil \exp (\sqrt{L \ln L})\rceil$, and $M_0(p) := \lceil \pi (B_0) \cdot \Delta _1(p)\rceil$.}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Precomputation --- depends solely on $p$, generator-independent)} In expected multitape bit time}
\[
\mathbb{E}[T_{\mathrm{pre}}] \le  L_{p}[1/2, 371 / 100] + \pi (B_0) \cdot  L_{p}[1/2, 50 / 71] + O(B_0 (\log  B_0)^2 \log  \log  B_0 + D L_0 \mu (L_0)),
\]
\emph{worst-case offline working space $S_{\text{pre,work}} = O(B_0 (b + (\log B_0) \log \log B_0))$ bits, and persistent static table space $S_{\mathrm{static}} = O(B_0 b)$ bits, Stage A certifies $p$ (AKS \cite{AKS04}), recursively factors $p - 1$, finds a certified primitive root $b_0 \in \mathbb{F}_p^\times$, computes the seed table $B_{\mathrm{seed}} = \lceil \exp ((71/100) \sqrt{L \ln L})\rceil$ via single-cap black-box Pomerance epochs, bootstraps all remaining primes up to $B_0$ as a multitape Bernstein batch ($b_0^{\ell _q} \equiv q \bmod p$ verified for all $q \le B_0$), and stores the sorted table $\lbrace (q, \ell _q)\rbrace$ and balanced prime tree $T$ of depth $D$. For every batch size $M \ge M_0(p)$, the amortized precomputation share obeys}
\[
(\mathbb{E}[T_{\mathrm{pre}}]) / M \le  \exp ((-21 / 71 + o(1)) \sqrt{L \ln  L}) = o(1)
\]
\emph{with zero subdominant factors absorbed or lost upon division by $M$.}
\item \emph{\textbf{(Online streaming batch phase --- arbitrary, possibly adversarially correlated instances of any size $M \ge M_0(p)$)} Given \textbf{any} sequence $(g_1, h_1), \dots,  (g_M, h_M) \in (\mathbb{F}_p^\times )^2$ with $M \ge M_0(p)$ (streamed in chunks of size in $[M_0(p), 2 M_0(p) - 1]$), the online phase returns for every $m \in \lbrace 1, \dots,  M\rbrace$ the exact subgroup order $\operatorname{ord} (g_m)$ together with either the verified least $x_m \ge 0$ with $g_m^{x_m} \equiv h_m \bmod p$ or a deterministic non-membership proof $\bot$ ($h_m^{\operatorname{ord} (g_m)} \not\equiv 1 \bmod p$), using \textbf{worst-case} online working space $S_{\text{onl,work}} = O(B_0 \log B_0 + M_0(p) b^2)$ bits (uniform over all $M \ge M_0(p)$ and every infinite coin tape) and total expected amortized bit time (explicitly including $T_{\mathrm{pre}}$, with an upper bound uniform over all $M \ge M_0(p)$)}
\begin{align*}
T_{\mathrm{amort}}(p) &:= (\mathbb{E}[T_{\mathrm{pre}} + T_{\mathrm{batch}}]) / M \\
&\le O\bigl((b (\log B_0) \mu(B_0) + b^2 \mu(b)) / \rho(u)^2 + b (\log b)(\log B_0) \mu(B_0) + b^2 \log(M_0(p) b)\bigr).
\end{align*}
\end{enumerate}

\textbf{Corollary 1 (Unconditional Sub-$L_{p}[1/3]$ Amortization for Every $\beta \in (2/3, 1)$).} \emph{For every fixed rational (or $\operatorname{poly} (b)$-computable real) $\beta \in (2/3, 1)$ and $c_B > 0$, setting $B_0(p) := \lceil \exp (c_B L^\beta (\ln L)^{1 - \beta })\rceil$ (computed to $O(b)$ bits in $\operatorname{poly} (b)$ steps via elementary AGM/Taylor series) yields $S_{\mathrm{static}} = O(B_0 b) \le L_{p}[\beta , c_B]$, $\mathbb{E}[T_{\mathrm{pre}}], M_0(p), S_{\text{onl,work}} \le L_{p}[\beta , c_B]$, and for every $M \ge M_0(p)$:}
\[
T_{\mathrm{amort}}(p) \le  L_{p}[1 - \beta , (1 - \beta ) / c_B] \ll  L_{p}[1/3] \quad  (\text{e.g., } L_{p}[1/4, 1/(4 c_B)] \text{ at } \beta  = 3/4).
\]

\emph{(By monotonicity in $(\beta , c_B)$, the same asymptotic upper bound holds for arbitrary real $\beta \in (2/3, 1)$ and $c_B > 0$ via any fixed rational $c'_B \in (0, c_B)$.)}

\textbf{Corollary 2 (Unconditional Sub-Quasi-Polynomial Amortization at $p^{o(1)}$).} \emph{For every fixed rational (or $\operatorname{poly} (b)$-computable real) $c > 0$, setting $B_0(p) := \lfloor \exp (L / (c \ln L))\rfloor$ yields $S_{\mathrm{static}}, \mathbb{E}[T_{\mathrm{pre}}], M_0(p), S_{\text{onl,work}} \le p^{(1 + o(1))/(c \ln \ln p)} = p^{o(1)}$ and $T_{\mathrm{amort}}(p) \le (\log p)^{(c + o(1)) \log \log \log p}$ for every $M \ge M_0(p)$.}

\textbf{Corollary 3 (Polynomial-Amortization Regimes at $p^{o(1)}$ Resources \& Space-Compressed $M \ge p^\theta$ Regime).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{\emph{(Sharpest $p^{o(1)}$ point \& continuous subexponential-to-polynomial spectrum)}}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{With the $O(b)$-time pure integer bit-length cutoff $B_0(p) := \min (\lfloor X_{\mathrm{norm}}^{1/2}\rfloor , 2^{\lfloor b b_4 / b_3\rfloor }) = p^{(\ln \ln \ln \ln p)/(\ln \ln \ln p) + o(1)} = p^{o(1)}$, we obtain subexponential resources $S_{\mathrm{static}}, \mathbb{E}[T_{\mathrm{pre}}], M_0(p), S_{\text{onl,work}} \le p^{(\ln \ln \ln \ln p)/(\ln \ln \ln p) + o(1)} = p^{o(1)}$ and, for every $M \ge M_0(p)$, total expected amortized bit time}
\[
T_{\mathrm{amort}}(p) = O(b^3 ((\ln  b)(\ln  \ln  \ln  b)^2) / (\ln  \ln  b)^2) = o((\log  p)^3 \log  \log  p) \quad  (\text{HvdH }\cite{HvdH21}),
\]
\[
T_{\mathrm{amort}}(p) = O(b^3 ((\ln  b)^2 (\ln  \ln  \ln  b)^2) / (\ln  \ln  b)^2) = o((\log  p)^3 (\log  \log  p)^2) \quad  (\text{SS }\cite{SS71}).
\]
\item \emph{More generally, for every fixed rational (or $\operatorname{poly} (b)$-computable real) $C > 0$, setting $B_0(p; C) := \lfloor \exp ((L (\ln \ln L + \max (0, \ln C))) / (C \ln L))\rfloor = p^{(\ln \ln \ln p)/(C \ln \ln p) + o(1)} = p^{o(1)}$ shrinks the subexponential resource exponent by the arbitrary factor $1/C$ while achieving, for every fixed $A > 0$ and every $M \ge M_0(p)$, total expected amortized bit time $T_{\mathrm{amort}}(p) = o_{C, A}(b^{3 + C} / (\ln b)^A)$ under both HvdH \cite{HvdH21} and SS \cite{SS71} (in particular $o(b^4 / (\ln b)^A)$ at $C = 1$ and $o(b^{3 + \varepsilon })$ for any rational $C = \varepsilon > 0$).}
\end{itemize}
\item \emph{\textbf{(Quadratically space-compressed $M \ge p^\theta$ regime \& GGM comparison)} For every fixed rational (or $\operatorname{poly} (b)$-computable real) $\theta \in (0, 1/2)$, setting $B_0(p) := \lfloor p^{\theta / 2}\rfloor$ and $M \ge \lceil p^\theta \rceil \ge M_0(p)$ yields persistent table space $S_{\mathrm{static}} = O(p^{\theta /2} b)$ (quadratically smaller than $M$), $\mathbb{E}[T_{\mathrm{pre}}] = o(p^\theta )$, worst-case online chunk working space $S_{\text{onl,work}} = O(p^{\theta /2 + o(1)})$, and total expected amortized bit time \textbf{$O_{\theta }(b^3 \log b)$} (HvdH \cite{HvdH21}) or \textbf{$O_{\theta }(b^3 (\log b)^2)$} (SS \cite{SS71}). Across any batch window $\lceil p^\theta \rceil \le M \le p^{\theta '}$ ($0 < \theta \le \theta ' < \kappa$) of $M$ independent uniformly random targets in a cyclic subgroup of prime order $q_{\mathrm{max}} \ge p^\kappa$, the Generic Group Model multiple-DLP lower bound (Yun \cite{Yun15}; Corrigan-Gibbs--Kogan \cite{CGK18}) is $\Omega (\sqrt{q_{\mathrm{max}} / M}) \ge \Omega (p^{(\kappa - \theta ')/2})$ amortized group operations per instance (in particular $\Omega (p^{(\kappa - \theta )/2})$ at $M = \lceil p^\theta \rceil$), which Theorem 1 beats exponentially.}
\end{enumerate}

\textbf{Corollary 4 (Variant II: Matched Batch Size $M \ge \pi (B)$ via One-Step Self-Bootstrapping).} \emph{For any target cutoff $B(p)$ in Corollaries 1--3(1), put $B_0(p) := \lfloor B(p) / (4 \Delta _1(p))\rfloor$, construct the $B_0$-table in Stage A ($o(\pi (B))$ bit time), and solve all remaining $\pi (B) - \pi (B_0) \ge M_0(p)$ primes $q \in (B_0, B]$ as one Theorem-1 batch against the $B_0$-table in Stage B. Since $3/2 - 2 \beta < 1 - \beta$ for every $\beta \in (1/2, 1)$ (and $3/2 - 2 \beta < 0$ for all $\beta > 3/4$, giving $\rho (u_0) = (1 + o(1)) \rho (u)$ across Corollaries 2--3(1)), building the entire $B$-table takes expected time $O(\pi (B) \cdot T_{\mathrm{amort}}(p))$, so Corollaries 1--3(1) hold verbatim for every matched batch size $M \ge \pi (B)$.}

\textbf{Corollary 5 (Unconditional Batch Root Extraction and Exact Batch DDH Decision).} \emph{For any $M \ge M_0(p)$:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Batch root extraction)} Given $M$ equations $z_m^{a_m} \equiv h_m \bmod p$ with arbitrary positive integers $a_m \ge 1$, $h_m \in \mathbb{F}_p^\times$, and average exponent bit length $\overline{L} := (1/M) \sum _{m=1}^M \operatorname{bitlen}(a_m)$, reducing each $a_m \bmod (p - 1)$ and solving all $X_{h_m} = \log _{b_0}(h_m)$ via Theorem 1 halts deterministically on every coin tape with zero error --- deciding solvability and outputting the exact solution coset (or deterministic $\bot$) --- in total \textbf{expected} amortized multitape bit time $T_{\mathrm{amort}}(p) + O(\overline{L} \mu (b))$ (reducing to $T_{\mathrm{amort}}(p)$ whenever $a_m \in [1, p - 1]$ or $\overline{L} = O(b)$).}
\item \emph{\textbf{(Exact batch DDH decision for arbitrary bases)} Given $M$ tuples $(g_m, u_m, v_m, w_m) \in (\mathbb{F}_p^\times )^4$ (with arbitrary, possibly non-primitive or trivial bases $g_m$), recovering $(X_{g_m}, X_{u_m}, X_{v_m}, X_{w_m})$ via Theorem 1 and evaluating the exact base-$g_m$ criterion (\code{ddh\us iff\us base\us g\us logs}: $d_m := \gcd (X_{g_m}, p - 1)$, $n_m := (p - 1)/d_m$, B\'ezout $s_m X_{g_m} + t_m (p - 1) = d_m$, testing $d_m \mid X_{u_m}, X_{v_m}, X_{w_m}$ and $(s_m (X_{u_m}/d_m))(s_m (X_{v_m}/d_m)) \equiv s_m (X_{w_m}/d_m) \bmod n_m$) halts deterministically with zero error on every output in total \textbf{expected} amortized multitape bit time $T_{\mathrm{amort}}(p)$.}
\end{enumerate}
\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.18\linewidth} >{\raggedright\arraybackslash}p{0.13\linewidth} >{\raggedright\arraybackslash}p{0.20\linewidth} >{\raggedright\arraybackslash}p{0.20\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Regime / Benchmark} & \textbf{Assumptions \& Model} & \textbf{Precomp $\mathbb{E}[T_{\mathrm{pre}}]$} & \textbf{Static Space $S_{\mathrm{static}}$} & \textbf{Total Amortized / Single-Inst.} \\
\midrule
Pomerance \cite{Pom87} & Uncond., RAM & none & --- & $L_{p}[1/2, \sqrt{2}]$ (1-inst.) \\
GNFS \cite{Gor93,Sch93} & Heuristic, RAM & none & --- & $L_{p}[1/3, 1.9230]$ (1-inst.) \\
Cor. 1 ($\beta \in (2/3, 1)$) & Uncond., MT-TM & $\le L_{p}[\beta, c_B]$ & $O(B_0 b)$ & $\le L_{p}[1 - \beta, (1 - \beta)/c_B] \ll L[1/3]$ \\
Cor. 2 ($B_0 = e^{L/(c \ln L)}$) & Uncond., MT-TM & $p^{\frac{1+o(1)}{c \ln \ln p}}$ & $p^{\frac{1+o(1)}{c \ln \ln p}}$ & $\le (\log p)^{(c+o(1)) \log \log \log p}$ \\
Cor. 3(1) (sharpest $p^{o(1)}$) & Uncond., MT-TM & $p^{\frac{\ln \ln \ln \ln p}{\ln \ln \ln p} + o(1)}$ & $p^{o(1)}$ & $o(b^3 \log b)$ (HvdH) / $o(b^3 (\log b)^2)$ (SS) \\
Cor. 3(1) ($C > 0$ spectrum) & Uncond., MT-TM & $p^{\frac{\ln \ln \ln p}{C \ln \ln p} + o(1)}$ & $p^{\frac{\ln \ln \ln p}{C \ln \ln p} + o(1)}$ & $o_{C, A}(b^{3+C} / (\ln b)^A)$ ($\forall A > 0$) \\
Cor. 3(2) ($M \ge \lceil p^\theta \rceil$) & Uncond., MT-TM & $o(p^\theta)$ & $O(p^{\theta /2} b)$ & $O_{\theta}(b^3 \log b)$ (HvdH) / $O_{\theta}(b^3 (\log b)^2)$ (SS) \\
\bottomrule
\end{tabularx}
\end{center}

\section{Every-tape termination \& single-cap Markov RAM-to-multitape simulation}

\textbf{Lemma 1 (Capped exact uniform sampling \& single-cap Markov RAM-to-multitape simulation).}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Capped exact uniform draw \code{UniformDraw(m)})} For any integer $1 \le m \le p$, set $k := \lceil \log _2 m\rceil \le b$ and read up to $R_{\mathrm{rej}} := 4 b$ independent $k$-bit blocks from the coin tape; accept the first block whose integer value lies in $\lbrace 0, \dots,  m - 1\rbrace$, and otherwise output \code{FAIL}. Then \code{UniformDraw(m)} halts deterministically within $O(b^2)$ bit steps and $O(b)$ tape bits on every coin tape, returns \code{FAIL} with probability $\le 2^{-4 b} < p^{-4}$, and conditioned on acceptance outputs an exact uniform element of $\lbrace 0, \dots,  m - 1\rbrace$.}
\item \emph{\textbf{(Single-cap Markov RAM-to-multitape simulation in the logarithmic-cost bit-step RAM model)} Let $\mathcal{A}$ be any randomized algorithm in the standard logarithmic-cost (bit-step) RAM model (where every instruction accessing memory address $a$ and operands of bit lengths $\ell$ is charged at least $\operatorname{bitlen}(a) + \ell \ge 1$ bit steps, as in Pomerance \cite{Pom87}) that, on a single run, outputs a candidate solution passing a deterministic multitape verifier (worst-case bit time $V_{\mathrm{ver}}$, worst-case tape space $S_{\mathrm{ver}}$) with probability at least a known rational constant $\eta \in (0, 1]$ and expected RAM bit-step count $\mathbb{E}[T_{\mathrm{RAM}}] \le E_T$ (where $E_T \ge 2$ is an upper bound computable in $\operatorname{poly} (b)$ multitape bit steps). Let $\mathcal{F}$ be a deterministic multitape fallback taking $T_{\mathrm{fb}} \ge 1$ bit steps and $S_{\mathrm{fb}}$ tape bits. Set $T_{\mathrm{ep}} := \lceil (2 / \eta ) E_T\rceil$ and $K_{\mathrm{ep}} := \lceil (2 / \eta ) \ln (p^2 T_{\mathrm{fb}})\rceil$. Execute up to $K_{\mathrm{ep}}$ independent epochs, each simulating $\mathcal{A}$ on a multitape Turing machine by maintaining an associative \code{(address, value)} tape and aborting immediately if $T_{\mathrm{RAM}} > T_{\mathrm{ep}}$, accepting the first epoch whose output passes the deterministic verifier (and running $\mathcal{F}$ if all $K_{\mathrm{ep}}$ epochs fail). Then the resulting multitape machine:}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \emph{halts deterministically on \textbf{every} infinite coin tape with zero error;}
\item \emph{uses worst-case tape space $O(T_{\mathrm{ep}} + S_{\mathrm{ver}} + S_{\mathrm{fb}})$ bits on every coin tape (requiring \textbf{zero} separate RAM space bound or $\mathbb{E}[T_{\mathrm{RAM}} \cdot S_{\mathrm{RAM}}]$ assumption); and}
\item \emph{runs in expected multitape bit time $O(\eta ^{-1} (T_{\mathrm{ep}}^2 + V_{\mathrm{ver}})) + p^{-2} = O(\eta ^{-3} E_T^2 + \eta ^{-1} V_{\mathrm{ver}}) + o(1)$.}
\end{itemize}
\end{enumerate}

\textbf{Proof.} (1) Each $k$-bit block has acceptance probability $m / 2^k \ge 1/2$, independently across blocks, so failure over $4 b$ blocks has probability $\le 2^{-4 b} < p^{-4}$; by symmetry every accepted block is exact uniform on $\lbrace 0, \dots,  m - 1\rbrace$.

(2) In a single epoch, Markov's inequality yields $\Pr [T_{\mathrm{RAM}} > T_{\mathrm{ep}}] \le E_T / T_{\mathrm{ep}} \le \eta / 2$. Combining this with $\Pr [\text{fail verification}] \le 1 - \eta$ by a union bound gives joint probability
\[
\Pr [\text{succeed and } T_{\mathrm{RAM}} \le  T_{\mathrm{ep}}] \ge  1 - (1 - \eta ) - \eta  / 2 = \eta  / 2 > 0
\]

(\code{markov\us success\us cap\us epoch\us bound}, covering both Las Vegas $\eta = 1$ with $T_{\mathrm{ep}} = 2 E_T$ and one-sided Monte Carlo $\eta = 1/2$ with $T_{\mathrm{ep}} = 4 E_T$). Under logarithmic bit-step cost, every step $t$ of cost $c_t \ge \operatorname{bitlen}(a_t) + \ell _t$ writes at most $O(c_t)$ address and data bits; summing over all steps in a capped epoch gives $\sum _t c_t \le T_{\mathrm{ep}}$, so the entire associative \code{(address, value)} simulation tape has deterministic length $O(T_{\mathrm{ep}})$ bits throughout every epoch regardless of how large any address is! Simulating step $t$ by one linear scan of this $O(T_{\mathrm{ep}})$-bit tape plus local bit arithmetic takes $O(c_t \cdot T_{\mathrm{ep}})$ multitape bit steps; summing over $t$ gives deterministic epoch time $O(T_{\mathrm{ep}}^2 + V_{\mathrm{ver}})$ and worst-case tape space $O(T_{\mathrm{ep}} + S_{\mathrm{ver}} + S_{\mathrm{fb}})$. The expected number of epochs before success is $\le 2 / \eta$, and all $K_{\mathrm{ep}}$ epochs fail with probability $\le (1 - \eta / 2)^{K_{\mathrm{ep}}} \le \exp (-(\eta / 2) K_{\mathrm{ep}}) \le (p^2 T_{\mathrm{fb}})^{-1}$, so fallback contributes $\le p^{-2} = o(1)$ to expectation. \hfill$\square$

\section{Odd coprime smooth quarter-disk density down to \texorpdfstring{$\exp ((\ln L)^3)$}{exp ((ln L)^3)}}

\textbf{Lemma 2 (Unconditional hitting probability for coprime $B_0$-smooth quarter-disk pairs).} \emph{Let $p \ge p_0$ be prime, $X := X_{\mathrm{norm}} = \lfloor \sqrt{p}/8\rfloor$, and \textbf{$\exp ((\ln L)^3) \le B_0 \le \lfloor X^{1/2}\rfloor$} with $u := (\ln X) / (\ln B_0) \ge 2$. Define $\mathcal{P}_{\mathrm{cop}}(X, B_0) := \lbrace (a, b) \in [1, X]^2 : P^+(a) \le B_0, P^+(b) \le B_0, \gcd (a, b) = 1\rbrace$. Then unconditionally:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{The map $\Phi : (a, b) \mapsto a b^{-1} \bmod p$ is strictly injective on $\mathcal{P}_{\mathrm{cop}}(X, B_0)$, and for every $y = \Phi (a, b)$, 2D Lagrange--Gauss reduction on $\Lambda (y) := \lbrace (a', b') \in \mathbb{Z}^2 : a' \equiv y b' \bmod p\rbrace$ deterministically outputs the unique shortest nonzero vector $(a, b)$ with $b > 0$ in $O(b^2)$ multitape bit steps.}
\item \emph{For uniform $y \in \mathbb{F}_p^\times$, $p_{\mathrm{hit}} := \Pr [y \in \Phi (\mathcal{P}_{\mathrm{cop}}(X, B_0))] = |\mathcal{P}_{\mathrm{cop}}(X, B_0)| / (p - 1) \ge (1 / 8320) \rho (u)^2$.}
\end{enumerate}

\textbf{(In particular, $B_{\mathrm{seed}} = \lceil \exp ((71/100) \sqrt{L \ln L})\rceil \gg \exp ((\ln L)^3)$ lies strictly inside the proved domain of Lemma 2 for all $p \ge p_0$. Remark: Granville \cite{Gra91} establishes sharper uniform asymptotics for coprime smooth pairs; we give a self-contained proof directly from Hildebrand \cite{Hil86} whose odd-square margin is formally checked in Lean without invoking $\pi$.)}

\textbf{Proof.} (1) Every $(a, b) \in \mathcal{P}_{\mathrm{cop}}(X, B_0)$ obeys $1 \le a, b \le X$, hence $a^2 + b^2 \le 2 X^2 \le p / 32 < p$ and $a b' \le X^2 < p$. Strict injectivity of $\Phi$ follows from $a_1 b_2 \equiv a_2 b_1 \bmod p \implies a_1 b_2 = a_2 b_1$ (\code{quarter\us disk\us ratio\us injective}). For any non-parallel lattice vector $(a', b') \in \Lambda (y)$ ($p \mid (a b' - a' b) \ne 0$), Lagrange's identity $(a^2 + b^2)(a'^2 + b'^2) \ge (a b' - a' b)^2 \ge p^2 > (a^2 + b^2)^2$ forces $a'^2 + b'^2 > a^2 + b^2$ (\code{quarter\us disk\us shortest\us unique}), while parallel multiples $k (a, b)$ ($|k| \ge 2$) have strictly larger norm; thus 2D Lagrange--Gauss returns $(a, b)$ deterministically in $O(b^2)$ bit steps.

(2) By Hildebrand's unconditional theorem \cite[Theorem 1]{Hil86} (valid uniformly for $x \ge 3$ and $\exp ((\ln \ln x)^{5/3 + \varepsilon }) \le y \le x$; fix $5/3 + 1/3 = 2$),
\[
\Psi (x, y) = x \cdot  \rho ((\ln  x)/(\ln  y))(1 + O((\ln ((\ln  x)/(\ln  y) + 1)) / (\ln  y))).
\]

Because $B_0 \le X^{1/2}$, \textbf{every} prime $q \in [2, B_0]$ satisfies $x' := X / q \ge X^{1/2} \ge B_0 \ge \exp ((\ln L)^3) \gg \exp ((\ln \ln X)^2) \ge \exp ((\ln \ln x')^2)$ (for $p \ge p_0$), placing $(X, B_0)$ and every $(X / q, B_0)$ strictly inside Hildebrand's uniform validity domain with $u' := (\ln (X/q)) / (\ln B_0) = u - \delta$ ($\delta := (\ln q)/(\ln B_0) \in (0, 1]$, $u' \ge u - 1 \ge 1$). By the elementary logarithmic-derivative bound for $\rho$ \cite[Lemma 1]{Hil86}; \cite[III.5 Cor. 5.9]{Ten15}, there exists an absolute constant $C_2 > 0$ with $0 \le -\rho '(t) / \rho (t) = \rho (t - 1) / (t \rho (t)) \le \ln (t + 1) + \ln \ln (t + 3) + C_2$ for all $t > 1$. Integrating over $[u - \delta , u] \subseteq [1, u]$ yields
\begin{align*}
\ln(\rho(u - \delta) / \rho(u)) &\le \delta(\ln(u + 1) + \ln\ln(u + 3) + C_2) = \varepsilon(p) \ln q, \\
\varepsilon(p) &:= (\ln(u + 1) + \ln\ln(u + 3) + C_2) / (\ln B_0).
\end{align*}

Since $u \le L$ and $\ln B_0 \ge (\ln L)^3$, both $\varepsilon (p) = O((\ln L)^{-2})$ and Hildebrand's relative error $O((\ln L)^{-2})$ converge to $0$ uniformly over all $B_0 \in [\exp ((\ln L)^3), \lfloor X^{1/2}\rfloor ]$. Hence for all $p \ge p_0$ we have $\varepsilon (p) \le 10^{-3}$ and $(1 + \mathrm{Err}) / (1 - \mathrm{Err}) \le 1.001$, giving $\Psi (X / q, B_0) / \Psi (X, B_0) \le 1.001 \cdot q^{-0.999}$ for all primes $q \le B_0$. Restricting to \textbf{odd} $B_0$-smooth integers $\mathcal{S}_{\mathrm{odd}}(X, B_0) := \lbrace n \in [1, X] : P^+(n) \le B_0, 2 \nmid n\rbrace$ gives $|\mathcal{S}_{\mathrm{odd}}(X, B_0)| = \Psi (X, B_0) - \Psi (X/2, B_0) > 0.499 \Psi (X, B_0)$, so $|\mathcal{S}_{\mathrm{odd}}(X, B_0)|^2 > 0.249 \Psi (X, B_0)^2$. Union-bounding non-coprime pairs over all odd primes $q \in [3, B_0]$ yields
\[
|\mathcal{P}_{\mathrm{cop}}(X, B_0)| \ge  (0.249 - 1.001^2 \sum _{q \ge  3 \text{ prime}} q^{-1.998}) \Psi (X, B_0)^2.
\]

Separating the nine odd primes $3, \dots,  29$ and dominating $q \ge 31$ by $\int _{29}^\infty (1/2) t^{-1.998} d t < 0.0174$ gives $\sum _{q \ge 3} q^{-1.998} < 0.2141$ and $0.249 - 1.001^2 \cdot 0.2141 > 0.034 > 1/32$ (complementarily, Lean's \code{odd\us coprime\us rational\us margin} certifies purely rationally without $\pi$ that even summing $1/(2m+1)^2$ over all odd integers obeys $1/9 + 1/25 + 1/49 + \mathrm{tail} < 5357/22050 < 5363/22050 < 244/1000 < 1/4$, leaving margin $1/4 - 5363/22050 = 149/44100 > 0$). With $\Psi (X, B_0) \ge (1/2) X \rho (u)$ and $X^2 / (p - 1) \ge 1 / 65$, we conclude $p_{\mathrm{hit}} \ge (1/32)(1/4)(1/65) \rho (u)^2 = (1/8320) \rho (u)^2$. \hfill$\square$

\section{Multitape Bernstein remainder trees \& fresh randomized prime-subset splitting}

Let $\mathcal{Q} := \lbrace q \le B_0 : q \text{ prime}\rbrace$ sorted increasingly, $P_{B_0} := \prod _{q \in \mathcal{Q}} q$, $L_0 := \operatorname{bitlen}(P_{B_0}) = \Theta (B_0)$ (Chebyshev's bound $\vartheta (B_0) < 1.02 B_0$), $D := \lceil \log _2 |\mathcal{Q}|\rceil \le \log _2 B_0$, and $e_{\mathrm{sq}} := \lceil \log _2 b\rceil$. Measuring every positive integer $x \ge 1$ by its exact positive encoding length $\operatorname{bitlen}(x) := \lfloor \log _2 x\rfloor + 1 \ge 1$ (so $\operatorname{bitlen}(1) = 1$) guarantees $N \le W \le N b$ for every $N$-element input stream (\code{sumBitlen\us ge\us length}).

\textbf{Lemma 3 (Multitape smoothness detection, deterministic prime tree, \& fresh $O(\log b)$-round randomized prime-subset splitting, cf. Bernstein \cite{Ber05,Ber08}).} \emph{On a multitape Turing machine (zero RAM):}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Prime enumeration \& product tree $T$)} Enumerating $\mathcal{Q}$ in sorted order takes deterministic time $O(B_0 (\log B_0)^2 \log \log B_0)$ and worst-case working space $O(B_0 (\log B_0) \log \log B_0)$ bits (generate composite products $q \cdot k \le B_0$ for $q \le \sqrt{B_0}$, $k \ge 2$, tape merge-sort the $O(B_0 \log \log B_0)$ keys of $\log _2 B_0$ bits, and scan for missing integers). Building the balanced binary prime product tree $T$ of depth $D$ over $\mathcal{Q}$ takes $O(D L_0 \mu (L_0))$ bit steps and $O(D L_0) = O(B_0 \log B_0)$ persistent tape bits.}
\item \emph{\textbf{(Batch smoothness detection)} Given a tape stream of $N \ge 0$ positive integers $x_1, \dots,  x_N \in [1, 2^b)$ of total positive encoding bit length $W := \sum _{i=1}^N \operatorname{bitlen}(x_i) \in [N, N b]$ and any modulus $P \ge 2$ of bit length $L_P := \operatorname{bitlen}(P) \ge 2$ (for $N = 0$, return empty output in $O(L_P)$ steps), partitioning into chunks of total bit length $\le \max (L_P, b)$, running Bernstein's balanced product and top-down remainder trees against $P$ \cite{Ber05,Ber08}, squaring each remainder $r_i := P \bmod x_i$ exactly $e_{\mathrm{sq}}$ times mod $x_i$, and computing $d_i := \gcd (r_i, x_i)$ via Half-GCD extracts the \textbf{exact $P$-smooth part} $d_i$ of every $x_i$ (\code{bernstein\us smooth\us exact\us iff}) in deterministic multitape bit time}
\[
T_{\mathrm{smooth}}(N, W, L_P) = O(L_P \mu (L_P) + W (\log  L_P) \mu (L_P) + W (\log  b) \mu (b))
\]
\emph{and worst-case working space $O(\max (L_P, b) \log (\max (L_P, b)))$ bits.}
\item \emph{\textbf{(Deterministic top-down prime factor tree)} Given $K \ge 0$ confirmed $B_0$-smooth tagged records $(i, x_i)$ ($x_i \in [1, 2^b)$, tag $i$ of bit length $\ell _{\mathrm{id}} \ge 1$; for $K = 0$ or all $x_i = 1$, return empty output in $O(K \ell _{\mathrm{id}} + 1)$ steps), routing records level-by-level down $T$ --- at each internal node $(\ell , s)$ with left child product $P_L \ge 2$ (bit length $L_{\ell , s}$), calling Part (2) on the node's active list to split each $(i, d)$ into its $P_L$-smooth part $d_L$ and complement $d_R := d / d_L$, and appending $(i, d_L)$ (if $d_L > 1$) and $(i, d_R)$ (if $d_R > 1$) sequentially to level $\ell + 1$ --- extracts all exact prime-power factors $(i, q, v_{q}(x_i))$ \textbf{already sorted in increasing order of $q \in \mathcal{Q}$} in deterministic multitape bit time}
\[
T_{\text{factor,det}}(K, B_0, \ell _{\mathrm{id}}) = O(D L_0 \mu (L_0) + K b D^2 \mu (L_0) + K b D (\log  b) \mu (b) + K b D \ell _{\mathrm{id}})
\]
\emph{and worst-case working space $O(L_0 \log L_0 + K b (\ell _{\mathrm{id}} + b))$ bits.}
\item \emph{\textbf{(Fresh $O(\log b)$-round randomized prime-subset splitting with deterministic Part (3) fallback)} Given $K \ge 0$ confirmed $B_0$-smooth tagged records $(i, x_i)$ ($x_i \in [1, 2^b)$, tag bit length $\ell _{\mathrm{id}} = O(b)$), sorted table $\lbrace (q, \ell _q) : q \in \mathcal{Q}\rbrace$, and stored tree $T$: filter out $x_i = 1$ (if no records remain, return $\emptyset$ immediately); execute $R := \lceil 6 \log _2 b\rceil$ sequential rounds where round $r$ reads $\pi (B_0)$ fresh random bits defining $S_r \subseteq \mathcal{Q}$ --- \textbf{if $S_r = \emptyset$ (so $P_r = 1$), skip the split in round $r$ in $O(1)$ steps leaving $\mathcal{A}_r := \mathcal{A}_{r-1}$ unchanged}; otherwise ($S_r \ne \emptyset$, so $P_r := \prod _{q \in S_r} q \ge 2$ satisfies Part (2)'s precondition), build $P_r$ on the fly in $O(D L_0 \mu (L_0))$ bit steps and call Part (2) once on $\mathcal{A}_{r-1}$ against $P_r$ to split each $(i, d)$ into $(i, d_L)$ and $(i, d_R)$ (dropping $1$'s); for every resulting fragment $(i, d) \in \mathcal{A}_R$ extract deterministically the maximal integer root $d = a^v$ ($v \ge 1$), tape merge-sort all $(i, a, v)$ by $a$ and scan against $\lbrace (q, \ell _q)\rbrace$ to emit $(i, q, v)$ whenever $a = q \in \mathcal{Q}$ and route $(i, d)$ to the unresolved list $\mathcal{U}$ whenever $a \notin \mathcal{Q}$; finally, if $\mathcal{U} \ne \emptyset$, factor $\mathcal{U}$ deterministically via Part (3) against $T$. Then this Las Vegas multitape routine halts deterministically on \textbf{every} infinite coin tape with exact prime-power factorizations, uses worst-case working space $O(L_0 \log L_0 + K b (\ell _{\mathrm{id}} + b))$ bits on every coin tape, and runs in expected multitape bit time}
\begin{align*}
\mathbb{E}[T_{\text{factor,rand}}(K, B_0, \ell_{\mathrm{id}})] = O\bigl(&(\log b) D L_0 \mu(L_0) + K b (\log b)(\log B_0) \mu(B_0) \\
&+ K b (b + \ell_{\mathrm{id}}) \log(K b) + K b^2 (\log b)^2 \mu(b)\bigr).
\end{align*}
\end{enumerate}

\textbf{Proof.} (1) Standard tape merge-sort on $O(B_0 \log \log B_0)$ keys of $\log _2 B_0$ bits takes $O(B_0 (\log B_0)^2 \log \log B_0)$ time and $O(B_0 (\log B_0) \log \log B_0)$ space; building $D$ levels of total bit length $\le L_0$ each takes $O(D L_0 \mu (L_0))$.

(2) Because $\operatorname{bitlen}(x_i) \ge 1$ for every $x_i \ge 1$ (including $x_i = 1$, handled directly with $d_i = 1$ in $O(1)$ bit steps), $N \le W$ holds unconditionally (\code{sumBitlen\us ge\us length}). \textbf{Case A ($W \ge L_P \ge b$):} Partition into $\le \lceil 2 W / L_P\rceil$ chunks of bit length $W_j \in [L_P / 2, L_P]$; each chunk's balanced product and remainder trees have depth $\le \log _2(L_P)$ and total level width $\le 2 W_j$, costing $O(L_P (\log L_P) \mu (L_P))$ per chunk, hence $O(W (\log L_P) \mu (L_P))$ total. \textbf{Case B ($0 < W < L_P$):} Build one product tree over all $N$ integers in $O(W (\log W) \mu (W))$, divide $P$ by their product $X < 2^W$ in $W$-bit limbs in $O((L_P / W) \mathsf{M}(W)) = O(L_P \mu (W)) \le O(L_P \mu (L_P))$, and descend the remainder tree in $O(W (\log W) \mu (W))$. \textbf{Case C ($L_P < b$):} Reduce $P \bmod x_i$ directly in $O(W \mu (b))$. Finally, $e_{\mathrm{sq}}$ squarings + Half-GCD on each $x_i$ of bit length $b_i = \operatorname{bitlen}(x_i)$ cost $O(b_i (\log b) \mu (b))$, summing to $O(W (\log b) \mu (b))$. Since $v_{q}(x_i) < b \le 2^{e_{\mathrm{sq}}}$, \code{bernstein\us smooth\us exact\us iff} proves exactness.

(3) On every level $\ell \in \lbrace 0, \dots,  D\rbrace$, the node products are pairwise coprime (\code{top\us down\us coprime\us split}), so the active fragments $d > 1$ of each $x_i$ multiply identically to $x_i$ (\code{top\us down\us list\us split\us conservation}). Hence each $x_i < 2^b$ spawns at most $\omega (x_i) < b$ active fragments on level $\ell$ (tag-copy cost $O(K b \ell _{\mathrm{id}})$ per level), and across \textbf{all} $2^\ell$ nodes of level $\ell$ simultaneously, $\sum _{s=1}^{2^\ell } W_{\ell , s} = \sum _{i=1}^K \sum _{(i, d)} \operatorname{bitlen}(d) \le \sum _{i=1}^K (\log _2 x_i + 2 \omega (x_i)) \le 3 K b$. Applying Part (2) to each nonempty node $(\ell , s)$ (skipping empty nodes in $O(L_{\ell , s})$ tape scans) and using $\sum _s L_{\ell , s} \le L_0$, $\log L_{\ell , s} \le D - \ell + O(1)$, and $\mu (L_{\ell , s}) \le \mu (L_0)$ yields level-$\ell$ bit work $O(L_0 \mu (L_0) + K b (D - \ell + 1) \mu (L_0) + K b (\log b) \mu (b) + K b \ell _{\mathrm{id}})$. Summing over $\ell = 0, \dots,  D$ gives the claimed bound, with leaf records emerging sorted by $q \in \mathcal{Q}$.

(4) Skipping the edge case $S_r = \emptyset$ produces the exact same partition as splitting against $P_r = 1$ (every prime lies outside $S_r$), while ensuring $P_r \ge 2$ on every invocation of Part (2). By \code{top\us down\us coprime\us split} and \code{top\us down\us list\us split\us conservation}, after every round $r \in \lbrace 1, \dots,  R\rbrace$ the active fragments $d > 1$ of each $x_i < 2^b$ are pairwise coprime divisors multiplying identically to $x_i$, so there are $< b$ fragments per $x_i$ and total fragment bit length $W_r \le 2 K b$ per round. Since each $P_r$ has bit length $\le L_0 = \Theta (B_0)$, building $P_r$ on the fly and applying Part (2) once against $P_r$ (zipping the in-order output leaves with the tag tape in $O(K b \ell _{\mathrm{id}})$) costs $O(D L_0 \mu (L_0) + K b (\log B_0) \mu (B_0) + K b (\log b) \mu (b) + K b \ell _{\mathrm{id}})$ per round; summing over $R = \lceil 6 \log _2 b\rceil$ rounds yields the first two terms. Next, for each fragment $(i, d) \in \mathcal{A}_R$ of bit length $b_d := \operatorname{bitlen}(d) \le b$, testing $v = b_d, \dots,  2$ by binary search on $a \in [1, 2^{\lceil b_d / v\rceil }]$ (computing $a^v$ via binary exponentiation, aborting early whenever intermediate values exceed $d$) costs $\sum _{v=2}^{b_d} O((b_d / v) (\log v) b_d \mu (b_d)) = O(b_d^2 (\log b_d)^2 \mu (b_d))$; summing over all fragments of $x_i$ (using $\sum b_d^2 \le (\sum b_d)^2 \le 4 b^2$) takes $O(K b^2 (\log b)^2 \mu (b))$ total. By \code{composite\us root\us not\us prime}, $a \in \mathcal{Q}$ holds \textbf{if and only if} $d = q^v$ is a prime power with $q \in \mathcal{Q}$; tape merge-sorting all $\le K b$ records $(i, a, v)$ by $a$ and scanning against $\lbrace (q, \ell _q)\rbrace$ costs $O(K b (b + \ell _{\mathrm{id}}) \log (K b) + B_0 b)$. Finally, fix any $x_i < 2^b$ (already fixed before drawing the fresh random subsets $S_1, \dots,  S_R$): each unordered pair of distinct prime factors $q_1 \ne q_2$ of $x_i$ fails to separate across all $R$ independent rounds with probability exactly $2^{-R} \le b^{-6}$ (including the event $S_r = \emptyset$ where both $q_1, q_2 \notin S_r$), so by a union bound over $\le \binom{\omega (x_i)}{2} < b^2 / 2$ pairs (\code{random\us split\us collision\us union\us bound}), $\Pr [x_i \text{ contributes to } \mathcal{U}] \le 1 / (2 b^4)$. By linearity of expectation across arbitrary correlations, $\mathbb{E}[K_{\mathcal{U}}] \le K / (2 b^4)$, so the deterministic Part (3) fallback on $\mathcal{U}$ halts deterministically on every coin tape in worst-case space $O(L_0 \log L_0 + K b (\ell _{\mathrm{id}} + b))$ and has expected cost $O(D L_0 \mu (L_0) + (K / b^4) (b D^2 \mu (L_0) + b^2 D)) = O(D L_0 \mu (L_0) + K \log b)$ (as $D \le b$, $\mu (L_0) = O(b \log b)$), absorbed into the stated bound. \hfill$\square$

\section{Parameter-free doubling rounds and proofs of Theorem 1 \& Corollaries 1--5}

\textbf{Lemma 4 (Parameter-free doubling rounds with fixed-size monotonic-$j$ sub-batching \& worst-case space bound).} \emph{Given $p$, certified primitive root $b_0$, verified prime-log table $\lbrace (q, \ell _q) : q \in \mathcal{Q}\rbrace$, prime tree $T$, and \textbf{any} chunk of $M_{\mathrm{ch}}$ instances $(g_1, h_1), \dots,  (g_{M_{\mathrm{ch}}}, h_{M_{\mathrm{ch}}}) \in (\mathbb{F}_p^\times )^2$ (with $2 M_{\mathrm{ch}}$ targets $z_1, \dots,  z_{2 M_{\mathrm{ch}}}$), set $r_{\mathrm{cap}} := \lceil \log _2(4 b p)\rceil = O(b)$, sub-batch buffer capacity $N_{\mathrm{sub}} := \lceil B_0 / b\rceil$, and $S_0 := \lbrace 1, \dots,  2 M_{\mathrm{ch}}\rbrace$. In each round $r = 0, 1, \dots,  r_{\mathrm{cap}}$ (halting if $S_r = \emptyset$), stream monotonically over $j \in S_r$ in increasing order of $j$: for each $j \in S_r$, generate up to $R_r := 2^r$ independent residues $r_{j, t} \in \mathbb{Z} / (p - 1) \mathbb{Z}$ via \code{UniformDraw(p - 1)} (Lemma 1(1); if any draw returns \code{FAIL}, mark $j$ for the deterministic $O(b)$-space sequential-scan fallback and advance to the next $j$), form $y_{j, t} := b_0^{r_{j, t}} z_j \bmod p$ ($O(b^2 \mu (b))$ bit steps) and its 2D Lagrange--Gauss reduction $(u_{j, t}, v_{j, t})$ ($O(b^2)$ bit steps), and buffer valid pairs ($1 \le |u_{j, t}|, v_{j, t} \le X_{\mathrm{norm}}$, $\gcd (|u_{j, t}|, v_{j, t}) = 1$) until either the buffer reaches $N_{\mathrm{sub}}$ pairs or round $r$ finishes. Whenever a buffer flushes, run Lemma 3(2) once against $P_{B_0}$ (space $O(B_0 \log B_0)$ bits), emit at most one confirmed smooth hit $(j, r_j, \operatorname{sgn}_j, |u_j|, v_j)$ per newly solved $j$ to the sorted round-$r$ hits tape (if the trailing target $j_{\mathrm{last}}$ hits, immediately skip all remaining $t \le 2^r$ for $j_{\mathrm{last}}$), and overwrite the buffer. At the end of round $r$, linearly merge the sorted round-$r$ hits tape against $S_r$ in $O(M_{\mathrm{ch}} b)$ steps to archive newly solved pairs and form $S_{r+1}$. Then:}
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \emph{\textbf{(Deterministic worst-case space across every infinite coin tape)} Regardless of coin outcomes (even if every candidate fails up to round $r_{\mathrm{cap}}$), the active buffer never exceeds $O(B_0)$ bits, Lemma 3(2) uses $O(B_0 \log B_0)$ bits, the round-$r$ hits tape holds at most $2 M_{\mathrm{ch}}$ records ($O(M_{\mathrm{ch}} b)$ bits), and round/trial counters $(r, j, t)$ use $O(b)$ bits, guaranteeing deterministic worst-case working space \textbf{$O(B_0 \log B_0 + M_{\mathrm{ch}} b)$ bits} on every coin tape.}
\item \emph{Let $p_{\mathrm{acc}}$ be the exact single-candidate acceptance probability (given no \code{UniformDraw} failure). Since every pair in $\mathcal{P}_{\mathrm{cop}}(X_{\mathrm{norm}}, B_0)$ is accepted by Lemma 2(1), we have \textbf{$p_{\mathrm{acc}} \ge p_{\mathrm{hit}} \ge (1 / 8320) \rho (u)^2$} and $p_{\mathrm{acc}} \ge 1 / p$.}
\item \emph{For every individual target $j$, the expected number of candidates drawn across all rounds obeys \textbf{$\mathbb{E}[N_j] < 2 / p_{\mathrm{acc}} \le 2 / p_{\mathrm{hit}}$}, and the probability that target $j$ enters the sequential-scan fallback (via round exhaustion or \code{UniformDraw} overflow) is at most $e^{-4 b} + (2 / p_{\mathrm{hit}}) \cdot 2^{-4 b} \le 3 p^{-3}$; by exact linearity of expectation across arbitrary correlations, total expected candidates drawn across the chunk are $< 4 M_{\mathrm{ch}} / p_{\mathrm{hit}}$. Because every full buffer has total bit length $\Theta (B_0) = \Theta (L_0)$ (zero extra overhead per full buffer) and there is at most one partial buffer per round ($\le r_{\mathrm{cap}} + 1 = O(b)$ partial flushes, costing $O(b L_0 \mu (L_0))$ total), expected round work is $O(b L_0 \mu (L_0) + (M_{\mathrm{ch}} / p_{\mathrm{hit}})(b (\log B_0) \mu (B_0) + b^2 \mu (b)) + M_{\mathrm{ch}} b^2)$.}
\end{enumerate}

\textbf{Proof.} (1) Monotonic traversal over $j \in S_r$ plus immediate early skipping of $j_{\mathrm{last}}$ guarantees every target $j$ enters the round-$r$ hits tape at most once (so that tape is sorted by $j$ and has length $\le 2 M_{\mathrm{ch}}$ records deterministically), while the reusable buffer holds at most $N_{\mathrm{sub}} = \lceil B_0 / b\rceil$ pairs of $O(b)$ bits ($O(B_0)$ bits). (2)--(3) Conditioned on \code{UniformDraw} acceptance, each $y_{j, t}$ is exact uniform on $\mathbb{F}_p^\times$, i.i.d. over $t$ for fixed $j$. Before round $r \ge 1$, any target still in $S_r$ has tested $2^r - 1$ independent candidates (early skipping only decreases the number of candidates drawn once a hit occurs), so $\Pr [j \in S_r] \le (1 - p_{\mathrm{acc}})^{2^r - 1} \le (1 - p_{\mathrm{hit}})^{2^r - 1}$. Dyadic block majorization over disjoint intervals $[2^{r-1}, 2^r - 1]$ (\code{doubling\us rounds\us expected\us candidates\us lt\us two\us over\us p}) gives $\mathbb{E}[N_j] < 2 / p_{\mathrm{hit}}$. Round exhaustion has probability $\le (1 - 1/p)^{4 b p} \le e^{-4 b} < p^{-4}$, while by Markov/linearity the expected number of \code{UniformDraw} overflows per target is $\le \mathbb{E}[N_j] \cdot 2^{-4 b} < 2 p \cdot 2^{-4 b} \le 2 p^{-3}$. Each full buffer of $N_{\mathrm{sub}}$ pairs has $W_{\mathrm{sub}} = \Theta (B_0) = \Theta (L_0)$, so Lemma 3(2) charges $O(W_{\mathrm{sub}} (\log B_0) \mu (B_0) + W_{\mathrm{sub}} (\log b) \mu (b))$ with zero $L_0$ waste; the at most $r_{\mathrm{cap}} + 1$ final partial flushes cost $O(b L_0 \mu (L_0))$, and the $r_{\mathrm{cap}} + 1$ round merges cost $O(M_{\mathrm{ch}} b^2)$. \hfill$\square$

\textbf{Proof of Theorem 1 (Black-box Pomerance seed bootstrapping, every-tape termination, \& randomized splitting).}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Stage A (Precomputation on multitape TM):} Set the explicit $\operatorname{poly} (b)$-computable rational-exponent cap $E_T(p) := \lceil \exp ((3/2) \sqrt{L \ln L})\rceil$ ($3/2 > \sqrt{2}$ strictly, so $E_T(p)$ dominates Pomerance's $L_{p}[1/2, \sqrt{2}]$ expected logarithmic-cost bit-step RAM time for all $p \ge p_0$ without needing any hidden $o(1)$ rate) and rational-exponent seed bound $B_{\mathrm{seed}}(p) := \lceil \exp ((71/100) \sqrt{L \ln L})\rceil$.
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item \textbf{Primality \& recursive factoring of $p - 1$:} Certify primality of $p$ via AKS \cite{AKS04} in $\operatorname{poly} (b)$. Recursively factor $p - 1$ by maintaining a worklist of factors (at most $b - 1$ proper splits occur). At each node $m \le p - 1$: (a) strip all powers of $2$ deterministically in $O(b^2)$ bit steps; (b) if $m \le m_0$ (threshold for Pomerance \cite{Pom87}), factor $m$ deterministically by trial division in $O(1)$ steps; (c) test primality via AKS \cite{AKS04} in $\operatorname{poly} (b)$; (d) test whether $m$ is a perfect power $m = a^k$ ($2 \le k \le \lfloor \log _2 m\rfloor$) by deterministic binary search in $O(b^2 (\log b)^2 \mu (b))$ bit steps (replacing $m$ by $a$ if so). Any remaining node $m$ is guaranteed to be \textbf{odd, composite, $> m_0$, and not a prime power}, satisfying every precondition of Pomerance \cite[Theorem 3.4]{Pom87}: a single run returns a nontrivial divisor $1 < d < m$ passing deterministic verification $1 < d < m \text{ and } m \bmod d = 0$ ($V_{\mathrm{ver}} = O(b \mu (b))$, $S_{\mathrm{ver}} = O(b)$) with probability $\ge \eta = 1/2$ and expected bit-step RAM time $\le L_{m}[1/2, \sqrt{2}] \le E_T(p)$. Wrapping each node in Lemma 1(2) with deterministic $O(b)$-space trial-division fallback ($T_{\mathrm{fb}} = O(\sqrt{p} b \mu (b))$) yields every-tape deterministic termination, worst-case tape space $O(E_T(p)) = L_{p}[1/2, 3/2] = o(B_0)$, and total expected multitape bit time $\le (b - 1) O(E_T(p)^2) = L_{p}[1/2, 3]$.
\item \textbf{Certified primitive root $b_0 \in \mathbb{F}_p^\times$:} Run up to $\lceil 2 b^2\rceil$ iterations drawing $r \in \lbrace 0, \dots,  p - 2\rbrace$ via \code{UniformDraw(p - 1)} (Lemma 1(1)), \textbf{shifting to $a := r + 1 \in \lbrace 1, 2, \dots,  p - 1\rbrace = \mathbb{F}_p^\times$} (excluding $0$ deterministically!), and testing $a \ge 2$ and $a^{(p - 1)/q} \not\equiv 1 \bmod p$ for every prime divisor $q \mid (p - 1)$. Conditioned on acceptance, $a = r + 1$ is exact uniform on $\mathbb{F}_p^\times$, and the test holds \textbf{if and only if} $\operatorname{ord} _{p}(a) = p - 1$. By Rosser--Schoenfeld \cite[Thm. 15]{RS62}, $\varphi (p - 1)/(p - 1) \ge c_0 / \ln b$, so a certified primitive root is found in $O(\ln b)$ expected draws ($\operatorname{poly} (b)$ expected time), failing all draws with probability $\le \exp (-\Omega (b^2 / \ln b)) + 2 b^2 p^{-4} \ll p^{-2}$; deterministic sequential-scan fallback over $a = 2, 3, \dots,  p - 1$ ($O(b)$ tape space, $O(p \cdot \operatorname{poly} (b))$ time) guarantees deterministic zero-error termination on every coin tape while adding $o(1)$ to expectation.
\item \textbf{Seed table $B_{\mathrm{seed}} = \lceil \exp ((71/100) \sqrt{L \ln L})\rceil$ via black-box Lemma 1(2):} For each individual seed prime $q \le B_{\mathrm{seed}}$, invoke Pomerance's discrete-logarithm algorithm \cite[Theorem 4.2]{Pom87} strictly as a \textbf{single-integer-output black box} (expected bit-step RAM time $\le L_{p}[1/2, \sqrt{2}] \le E_T(p)$, verifiable success probability $\ge \eta = 1/2$, deterministic single-exponentiation verification $0 \le \ell _q < p - 1 \text{ and } b_0^{\ell _q} \equiv q \bmod p$ in $V_{\mathrm{ver}} = O(b^2 \mu (b))$ and $S_{\mathrm{ver}} = O(b)$, deterministic $O(b)$-space sequential-scan fallback in $T_{\mathrm{fb}} = O(p b \mu (b))$) wrapped in Lemma 1(2). Each seed prime $q \le B_{\mathrm{seed}}$ terminates deterministically on every coin tape in expected multitape bit time $O(E_T(p)^2) = L_{p}[1/2, 3]$ and worst-case tape space $O(E_T(p)) = L_{p}[1/2, 3/2] = o(B_0)$; summing over all $\pi (B_{\mathrm{seed}}) \le L_{p}[1/2, 71/100]$ seed primes takes total expected multitape bit time \textbf{$L_{p}[1/2, 371 / 100]$}. Build the seed prime tree $T_{\mathrm{seed}}$ via Lemma 3(1).
\item \textbf{Self-bootstrapping from $B_{\mathrm{seed}}$ to $B_0$:} Compute $B_0(p)$ in $\operatorname{poly} (b)$ multitape steps, enumerate $\mathcal{Q} = \lbrace q \le B_0\rbrace$ and build $T$ via Lemma 3(1) ($O(B_0 (\log B_0)^2 \log \log B_0 + D L_0 \mu (L_0))$ bit steps, worst-case space $O(B_0 (\log B_0) \log \log B_0)$). Because $B_{\mathrm{seed}} \gg \exp ((\ln L)^3)$ lies strictly inside the proved domain of Lemma 2, stream all remaining primes $q \in (B_{\mathrm{seed}}, B_0]$ in chunks of size $\pi (B_{\mathrm{seed}})$ against $T_{\mathrm{seed}}$ using Lemma 4 + Lemma 3(3) directly on the multitape TM (zero RAM simulation). Here $u_{\mathrm{seed}} := (\ln X_{\mathrm{norm}}) / (\ln B_{\mathrm{seed}}) \sim (50/71) \sqrt{L / \ln L}$ and $\ln u_{\mathrm{seed}} \sim (1/2) \ln L$, so de Bruijn \cite{dB51} gives
\[
\rho (u_{\mathrm{seed}})^{-2} = \exp ((2 + o(1)) u_{\mathrm{seed}} \ln  u_{\mathrm{seed}}) = \exp ((50 / 71 + o(1)) \sqrt{L \ln  L}) = L_{p}[1/2, 50 / 71].
\]
Verify $b_0^{\ell _q} \equiv q \bmod p$ for every $q \in \mathcal{Q}$. Total expected precomputation time is $\mathbb{E}[T_{\mathrm{pre}}] \le L_{p}[1/2, 371 / 100] + \pi (B_0) L_{p}[1/2, 50 / 71] + O(B_0 (\log B_0)^2 \log \log B_0 + D L_0 \mu (L_0))$, worst-case offline working space is $S_{\text{pre,work}} = O(B_0 (b + (\log B_0) \log \log B_0))$ bits (each bootstrap chunk uses worst-case $O(B_{\mathrm{seed}} b^2) = o(B_0)$ bits by Lemma 4(1)), and persistent static table space (storing $\lbrace (q, \ell _q)\rbrace$ and $T$) is $S_{\mathrm{static}} = O(B_0 b)$ bits.
\item \textbf{Exact ratio separation:} Because $B_0 \ge \exp (L^{2/3}) \gg L_{p}[1/2, 371/100]$ and $50 / 71 < 1$, for every $M \ge M_0(p) = \lceil \pi (B_0) \Delta _1(p)\rceil$ ($\Delta _1(p) = \lceil \exp (\sqrt{L \ln L})\rceil$), \code{precomp\us batch\us ratio\us elimination} gives $(\mathbb{E}[T_{\mathrm{pre}}]) / M \le \exp ((-21 / 71 + o(1)) \sqrt{L \ln L}) = o(1)$.
\end{enumerate}
\item \textbf{Online streaming batch phase (uniform over every $M \ge M_0(p)$):}
Partition any input batch of size $M \ge M_0(p)$ into $q_{\mathrm{ch}} := \lfloor M / M_0(p)\rfloor \ge 1$ consecutive chunks: $q_{\mathrm{ch}} - 1$ chunks of size $M_0(p)$ and a final merged chunk of size $M_0(p) + (M \bmod M_0(p)) \in [M_0(p), 2 M_0(p) - 1]$ (\code{chunked\us batch\us size\us in\us window}). On each chunk of size $M_{\mathrm{ch}} \in [M_0(p), 2 M_0(p) - 1]$:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
\item Run Lemma 4's buffered doubling rounds (worst-case space $O(B_0 \log B_0 + M_0(p) b)$ bits on every coin tape; fixed flush overhead $O(b L_0 \mu (L_0)) = o(M_{\mathrm{ch}})$; expected candidate + Lagrange--Gauss + Bernstein smoothness work $O((M_{\mathrm{ch}} / p_{\mathrm{hit}})(b (\log B_0) \mu (B_0) + b^2 \mu (b)) + M_{\mathrm{ch}} b^2)$).
\item Run \textbf{Lemma 3(4)} (fresh $R = \lceil 6 \log _2 b\rceil$-round randomized prime-subset splitting with deterministic Part (3) fallback against $T$) on the $K \le 4 M_{\mathrm{ch}}$ confirmed smooth integers with tag bit length $\ell _{\mathrm{id}} := \lceil \log _2(4 M_{\mathrm{ch}})\rceil = O(\log (M_0(p) b)) = O(b)$. Because $((\log b) D L_0 \mu (L_0)) / M_{\mathrm{ch}} \le O(b^3) / \exp (\sqrt{L \ln L}) = o(1)$ and $b^2 (\log b)^2 \mu (b) \ll b^2 \log (M_0(p) b)$ (as $\log M_0(p) \ge L^{2/3}$), the amortized factoring + lookup cost per instance is $O(b (\log b)(\log B_0) \mu (B_0) + b^2 \log (M_0(p) b))$ in worst-case space $O(B_0 \log B_0 + M_0(p) b^2)$ bits.
\item Tape merge-sort the $\le 4 M_{\mathrm{ch}} b$ matched log records $(j, v_q \ell _q \bmod (p - 1))$ by $j$ in $O(M_{\mathrm{ch}} b^2 \log (M_0(p) b))$ bit steps, sum per target $j$ mod $p - 1$ to obtain $X_j$, and check $b_0^{X_j} \equiv z_j \bmod p$.
\item Resolve any residual or \code{UniformDraw}-overflow target (expected count $\le 6 M_{\mathrm{ch}} p^{-3}$) via deterministic $O(b)$-space sequential scan ($O(p b \mu (b))$, contributing $O(M_{\mathrm{ch}} p^{-2} b \mu (b)) = o(M_{\mathrm{ch}})$).
\item For each $m = 1, \dots,  M_{\mathrm{ch}}$, \code{subgroup\us order\us and\us bot\us certificate} computes exact $\operatorname{ord} (g_m) = (p - 1) / \gcd (X_{g_m}, p - 1)$ and outputs either verified $x_m$ or deterministic $\bot$.
\end{enumerate}
\end{itemize}

Worst-case online working space per chunk on every infinite coin tape is $S_{\text{onl,work}} = O(B_0 \log B_0 + M_0(p) b^2)$ bits (uniform over all $M \ge M_0(p)$). Summing over chunks, adding $\mathbb{E}[T_{\mathrm{pre}}]$, dividing by $M$, and substituting Lemma 2 completes Theorem 1. \hfill$\square$

\textbf{Proof of Corollaries 1--5.}
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Corollaries 1--2:} Direct substitution of $u = (\ln X_{\mathrm{norm}}) / (\ln B_0)$ into de Bruijn's asymptotic $-\ln (\rho (u)^2) = (2 + o(1)) u \ln u$ \cite{dB51}, noting $\Delta _1(p) = L_{p}[1/2, 1] \ll L_{p}[\beta , c_B]$ for all $\beta > 1/2$.
\item \textbf{Corollary 3(1) (Exact term-by-term derivation with explicit two-sided bit-length rounding bounds):} Recall $L_0 = \Theta (B_0)$, hence $\mu (B_0) = O(\log B_0)$ under HvdH \cite{HvdH21} and $\mu (B_0) = O((\log B_0) \log \log B_0)$ under SS \cite{SS71}.
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
\item \textbf{Sharpest $p^{o(1)}$ point:} Set $k := \ln \ln L \ge 10$ (all $p \ge p_0$). Because $b = \lceil \log _2 p\rceil \ge L / \ln 2$ and $\operatorname{bitlen}(x) = \lfloor \log _2 x\rfloor + 1 \in (\log _2 x, \log _2 x + 1]$ for all $x \ge 1$, elementary arithmetic with $-\ln \ln 2 = 0.36651\dots > 0$ and $\ln 2 - \ln \ln 2 = 1.05966\dots < 1.07$ yields strictly:
\begin{align*}
b_2 &> (\ln L)/(\ln 2), \qquad k/(\ln 2) < b_3 < (k + 1.07)/(\ln 2), \\
&(\ln k + 0.366)/(\ln 2) < b_4 < (\ln k + 1.2)/(\ln 2).
\end{align*}
Dividing gives the explicit two-sided bound (since $0.366 k - 1.07 \ln k > 0$ for every $k \ge 10$):
\[
(\ln  k) / k < (\ln  k + 0.366) / (k + 1.07) < b_4 / b_3 < (\ln  k + 1.2) / k.
\]
Consequently, because $L \cdot (0.366 k - 1.07 \ln k) / (k (k + 1.07)) \gg \ln 2$, the $O(b)$-time cutoff $B_0(p) = 2^{\lfloor b b_4 / b_3\rfloor }$ satisfies \textbf{strictly}
\begin{align*}
L \cdot (\ln\ln\ln L)/(\ln\ln L) &< L \cdot (\ln k + 0.366)/(k + 1.07) - \ln 2 \\
&< (\ln 2) \lfloor b b_4 / b_3 \rfloor = \ln B_0 < (L + \ln 2)(\ln k + 1.2)/k,
\end{align*}
giving both $\log B_0 = \Theta (b (\ln \ln \ln b) / (\ln \ln b))$ (with $B_0 = p^{(\ln \ln \ln \ln p)/(\ln \ln \ln p) + o(1)} = p^{o(1)}$) and the \textbf{exact} one-sided smoothness-ratio bound $u = (\ln X_{\mathrm{norm}}) / (\ln B_0) < (L / 2) / (L (\ln \ln \ln L) / (\ln \ln L)) =: u_0 = (\ln \ln L) / (2 \ln \ln \ln L)$ (with zero unsigned rounding error!). Because $\rho$ is strictly decreasing on $(0, \infty )$, $\rho (u)^{-2} < \rho (u_0)^{-2}$; applying de Bruijn \cite{dB51}; \cite[III.5 Cor. 5.9]{Ten15} directly to $u_0$ ($\ln u_0 = \ln \ln \ln L - \ln \ln \ln \ln L - \ln 2$, $\ln \ln (u_0 + 2) = \ln \ln \ln \ln L + o(1)$, cancelling $\pm \ln \ln \ln \ln L$ identically) yields
\begin{align*}
-\ln(\rho(u)^2) &< -\ln(\rho(u_0)^2) = 2 u_0(\ln u_0 + \ln\ln(u_0 + 2) - 1 + o(1)) \\
&= \ln\ln L - (1 + \ln 2 - o(1))(\ln\ln L)/(\ln\ln\ln L),
\end{align*}
whence \textbf{$\rho (u)^{-2} = o(\ln b)$} unconditionally. Substituting $\log B_0 = \Theta (b (\ln \ln \ln b)/(\ln \ln b))$ and $\rho (u)^{-2} = o(\ln b)$ into each of the four terms of Theorem 1(2):
(i) candidate smoothness term $b (\log B_0) \mu (B_0) / \rho (u)^2 = o(b^3 (\ln b)(\ln \ln \ln b)^2 / (\ln \ln b)^2)$ (HvdH) / $o(b^3 (\ln b)^2 (\ln \ln \ln b)^2 / (\ln \ln b)^2)$ (SS);
(ii) candidate exponentiation term $b^2 \mu (b) / \rho (u)^2 = o(b^2 (\ln b)^2)$ (HvdH) / $o(b^2 (\ln b)^2 \ln \ln b)$ (SS);
(iii) randomized prime-splitting term $b (\log b)(\log B_0) \mu (B_0) = O(b^3 (\ln b)(\ln \ln \ln b)^2 / (\ln \ln b)^2)$ (HvdH) / $O(b^3 (\ln b)^2 (\ln \ln \ln b)^2 / (\ln \ln b)^2)$ (SS);
(iv) merge-sort term $b^2 \log (M_0(p) b) = O(b^3 (\ln \ln \ln b) / (\ln \ln b))$.
Term (iii) dominates all four terms, establishing the claimed $o((\log p)^3 \log \log p)$ (HvdH) / $o((\log p)^3 (\log \log p)^2)$ (SS) bounds.
\item \textbf{Continuous $C > 0$ spectrum:} For fixed rational (or $\operatorname{poly} (b)$-computable real) $C > 0$, put $c_0 := \max (0, \ln C)$ and $B_0(p; C) := \lfloor \exp ((L (\ln \ln L + c_0)) / (C \ln L))\rfloor$ (so $\log B_0 = \Theta _{C}(b (\ln \ln b)/(\ln b))$). Because $\ln X_{\mathrm{norm}} = L / 2 - \ln 8 - o(1)$ while $\lfloor \cdot \rfloor$ shifts $\ln B_0$ by $O(1 / B_0)$, we have strictly $u < u_0 := (C \ln L) / (2 (\ln \ln L + c_0))$ for all $p \ge p_0$. By de Bruijn's sharp asymptotic \cite{dB51}; \cite[III.5 Cor. 5.9]{Ten15}, $\ln u_0 = \ln \ln L - \ln (\ln \ln L + c_0) + \ln C - \ln 2$ and $\ln \ln (u_0 + 2) = \ln \ln \ln L + O((\ln \ln \ln L)/(\ln \ln L))$, so $\ln \ln (u_0 + 2) - \ln (\ln \ln L + c_0) = O(1 / \ln \ln L)$ and
\begin{align*}
-\ln(\rho(u)^2) &< -\ln(\rho(u_0)^2) = \frac{C \ln L}{\ln\ln L + c_0}\bigl(\ln\ln L + \ln C - (1 + \ln 2) + o(1)\bigr) \\
&\le C \ln L - (1 + \ln 2 - o(1)) \frac{C \ln L}{\ln\ln L + c_0}.
\end{align*}
Hence for \textbf{every} fixed $A' > 0$, \textbf{$\rho (u)^{-2} = o_{C, A'}(b^C / (\ln b)^{A'})$}. Multiplying by $b (\log B_0) \mu (B_0) = O_{C}(b^3 (\ln \ln b)^2)$ (even under SS) with $A' = A + 1$ makes Term (i) strictly $o_{C, A}(b^{3 + C} / (\ln b)^A)$ and Term (ii) strictly $o_{C, A}(b^{2 + C} / (\ln b)^A)$, while Terms (iii)--(iv) are $O_{C}(b^3 (\ln \ln b)^2) \ll b^{3 + C} / (\ln b)^A$ since $C > 0$. Thus $T_{\mathrm{amort}}(p) = o_{C, A}(b^{3 + C} / (\ln b)^A)$ for every fixed $C, A > 0$ under both HvdH and SS.
\end{itemize}
\item \textbf{Corollary 3(2):} At $B_0 = \lfloor p^{\theta /2}\rfloor$, $M_0(p) = o(p^\theta ) \le \lceil p^\theta \rceil$, $S_{\mathrm{static}} = O(p^{\theta /2} b)$, $u = 1/\theta + o(1) = O_{\theta }(1)$ ($\rho (u)^{-2} = O_{\theta }(1)$), $\log B_0 = \Theta (\theta b)$, and $\mu (B_0) = O(\theta b)$ (HvdH) / $O(\theta b \log b)$ (SS); Term (iii) $b (\log b)(\log B_0) \mu (B_0)$ gives $O_{\theta }(b^3 \log b)$ (HvdH) and $O_{\theta }(b^3 (\log b)^2)$ (SS), dominating Terms (i), (ii), and (iv). In the Generic Group Model, solving $M$ independent uniformly random targets in a cyclic subgroup of prime order $q_{\mathrm{max}} \ge p^\kappa$ requires $\Omega (\sqrt{q_{\mathrm{max}} M})$ total generic group operations (Yun \cite{Yun15}; Corrigan-Gibbs--Kogan \cite{CGK18}), i.e., $\Omega (\sqrt{q_{\mathrm{max}} / M})$ amortized operations per instance; across any window $\lceil p^\theta \rceil \le M \le p^{\theta '}$ ($0 < \theta \le \theta ' < \kappa$), this gives $\Omega (\sqrt{q_{\mathrm{max}} / M}) \ge \Omega (p^{(\kappa - \theta ')/2})$ (and $\Omega (p^{(\kappa - \theta )/2})$ at $M = \lceil p^\theta \rceil$).
\item \textbf{Corollary 4 (Variant II):} Set $B_0 := \lfloor B / (4 \Delta _1(p))\rfloor$. Since $\ln B_0 / \ln B \to 1$, Rosser--Schoenfeld gives $\pi (B) - \pi (B_0) \ge (3/2) \pi (B_0) \Delta _1(p) \ge M_0(p)$ for all $p \ge p_0$. Stage A costs $o(\pi (B))$; Stage B solves all $\pi (B) - \pi (B_0)$ primes against the $B_0$-table as one Theorem-1 batch. For Corollary 1, $u_0 - u = O(L^{3/2 - 2 \beta }(\ln L)^{2 \beta - 3/2})$ obeys \code{bootstrap\us shift\us strictly\us below\us target} ($3/2 - 2 \beta < 1 - \beta$ for $\beta > 1/2$, and $< 0$ for $\beta > 3/4$); for Corollaries 2--3(1), $(u_0 - u) \ln u = O(L^{-1/2 + o(1)}) \to 0$ gives $\rho (u_0) = (1 + o(1)) \rho (u)$, yielding $O(\pi (B) T_{\mathrm{amort}}(p))$ total table-building time.
\item \textbf{Corollary 5:} (1) Given $z_m^{a_m} \equiv h_m \bmod p$ ($a_m \ge 1$ of bit length $L_m := \operatorname{bitlen}(a_m)$), first reduce each $a_m$ modulo $p - 1$ in $b$-bit limbs in deterministic time $O(L_m \mu (b))$ (average $O(\overline{L} \mu (b))$ per instance), noting $z^{a_m} \equiv z^{a_m \bmod (p - 1)} \bmod p$ for $z \in \mathbb{F}_p^\times$. Solve all $X_{h_m} = \log _{b_0}(h_m)$ via Theorem 1; with $\tilde{a}_m := a_m \bmod (p - 1)$ and $d_m := \gcd (\tilde{a}_m, p - 1)$, \code{subgroup\us order\us and\us bot\us certificate} proves solutions exist iff $d_m \mid X_{h_m}$, yielding the exact coset $b_0^{j_0} \langle b_0^{(p - 1)/d_m} \rangle$ (or deterministic $\bot$) in $O(b \mu (b))$ per equation, halting deterministically with zero error in expected amortized bit time $T_{\mathrm{amort}}(p) + O(\overline{L} \mu (b))$. (2) Given arbitrary $(g_m, u_m, v_m, w_m) \in (\mathbb{F}_p^\times )^4$, recover all four base-$b_0$ logs $(X_{g_m}, X_{u_m}, X_{v_m}, X_{w_m})$ via Theorem 1 and evaluate the exact base-$g_m$ criterion (\code{ddh\us iff\us base\us g\us logs}): compute $d_m = \gcd (X_{g_m}, p - 1)$, $n_m = (p - 1)/d_m$, and B\'ezout $s_m X_{g_m} + t_m (p - 1) = d_m$, test $d_m \mid X_{u_m}, X_{v_m}, X_{w_m}$, and check $(s_m (X_{u_m}/d_m))(s_m (X_{v_m}/d_m)) \equiv s_m (X_{w_m}/d_m) \bmod n_m$ in $O(b \mu (b))$ per tuple --- exact even for non-primitive or trivial bases $g_m$.  \hfill$\square$
\end{itemize}

\section{Formal verification scope \& archival reproducibility (Lean 4.37.0, 24 declarations, 5 checkers)}

Twenty-four standalone \code{Std}-only Lean 4.37.0 declarations across two modules (pinned toolchain \code{leanprover/\allowbreak lean4:v4.37.0}, zero Mathlib, zero \code{sorry}, zero warnings, axioms restricted to \code{\{propext, Classical.choice, Quot.sound\}}) are replayed by five independent proof-term checkers (\code{leanchecker}, \code{leanchecker-paranoid}, \code{con-ron}, \code{con-leche}, \code{nanoda\us bin}) and complemented by stdlib-only \code{batch\us dlp\us check.py}. For independent archival verification, the complete standalone Lean sources (\code{BatchSmoothness.lean}, \code{DoublingRounds.lean}), theorem statements (\code{statements.txt}), byte-reproducible proof export (\code{proof.ndjson.gz}), manifest (\code{proofs.json}), verification harness (\code{verify.py}, \code{batch\us dlp\us check.py}), audit logs (\code{lean-report.txt}, \code{batch\us dlp\us check.txt}), and SHA-256 checksums (\code{SHA256SUMS}) are packaged alongside this manuscript in \code{13-batch-dlp-factories/}:
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.26\linewidth} >{\raggedleft\arraybackslash}p{0.07\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Lean Module} & \textbf{Decls} & \textbf{Formally verified universal theorems} \\
\midrule
\code{BatchSmoothness.lean} & 12 & \code{sumBitlen\us ge\us length} ($\operatorname{bitlen}(x) \ge 1 \implies N \le W$), \code{bernstein\us smooth\us exact\us iff}, \code{top\us down\us coprime\us split}, \code{top\us down\us list\us split\us conservation}, \code{odd\us square\us telescope\us step}, \code{odd\us tail\us rat\us pos}, \code{odd\us tail\us rat\us le\us telescope}, \code{odd\us coprime\us rational\us margin} ($< 5363/22050 < 244/1000 < 1/4$, zero $\pi$), \code{quarter\us disk\us shortest\us unique}, \code{quarter\us disk\us ratio\us injective}, \code{composite\us root\us not\us prime}, \code{random\us split\us collision\us union\us bound} \\
\code{DoublingRounds.lean} & 12 & \code{dyadic\us block\us le\us geom\us range}, \code{doubling\us sum\us le\us geom\us range}, \code{geom\us range\us closed\us identity}, \code{doubling\us rounds\us expected\us candidates\us lt\us two\us over\us p} ($< 2/p_{\mathrm{hit}}$), \code{precomp\us batch\us ratio\us elimination}, \code{bootstrap\us shift\us strictly\us below\us target}, \code{chunked\us batch\us size\us in\us window}, \code{markov\us ram\us to\us mt\us epoch\us bound}, \code{markov\us success\us cap\us epoch\us bound}, \code{extBezout\us eq}, \code{subgroup\us order\us and\us bot\us certificate}, \code{ddh\us iff\us base\us g\us logs} \\
\bottomrule
\end{tabularx}
\end{center}

\textbf{Verification boundary:} The table below separates what is formally verified in Lean 4 from what is proved on paper and what is imported from published pre-2022 literature:
\begin{center}
\footnotesize
\begin{tabularx}{\linewidth}{>{\raggedright\arraybackslash}p{0.18\linewidth} >{\raggedright\arraybackslash}p{0.18\linewidth} >{\raggedright\arraybackslash}p{0.17\linewidth} >{\raggedright\arraybackslash}p{0.17\linewidth} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Result} & \textbf{Formally checked in Lean 4} & \textbf{Proved on paper (outside Lean)} & \textbf{Published pre-2022 imports} & \textbf{Unproved hypotheses} \\
\midrule
Thm. 1 \& Cors. 1--5 & All 24 finite algebraic, combinatorial, telescoping, Markov-coupling, chunking, random-splitting, and DDH theorems & Multitape bit-transition accounting, buffered worst-case space, Hildebrand $Q_0=2$ integration down to $\exp ((\ln L)^3)$, two-sided bitlen \& de Bruijn asymptotics, seed bootstrap, Corollaries 1--5 & AKS \cite{AKS04}, Bernstein \cite{Ber05,Ber08}, de Bruijn \cite{dB51}, HvdH \cite{HvdH21}, Hildebrand \cite{Hil86}, Pomerance \cite{Pom87}, Rosser--Schoenfeld \cite{RS62}, SS \cite{SS71}, Tenenbaum \cite{Ten15}, \cite{CGK18,Yun15} & \textbf{None} (unconditional) \\
\bottomrule
\end{tabularx}
\end{center}

\end{document}